\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\newcommand{\CoverClassification}{%
  \noindent{\small\textit{Mathematics Subject Classification (2020).}
  Primary 15A03. Secondary 12F10, 51E20.}}
\newcommand{\CoverMetadata}{%
  \section*{Classification and contributions}
  \noindent\textit{arXiv subject classes.} Primary math.CO (Combinatorics).
  Secondary math.RA (Rings and Algebras).

  \smallskip
  \noindent\textit{Keywords.} Field reduction, Grassmannians, subspace
  covers, scalar extension, flags, independent representatives.

  \smallskip
  \noindent\textit{Contributor.} Mingli Yuan
  (\href{https://orcid.org/0000-0002-6202-5671}{ORCID 0000-0002-6202-5671}).

  \smallskip
  \noindent\textit{Contributions and use of AI.}
  Mingli Yuan proposed the research problem of retaining linear information
  across possible future requests and studying the effect of extending
  the scalar field. In dialogue with the author, OpenAI's ChatGPT
  developed the formulation in terms of nested covers, the proofs and
  the examples. ChatGPT and Codex assisted with the literature search,
  internal checks, figures and manuscript preparation. The text was
  primarily AI-generated. The proofs are self-contained and do not
  depend on the computational checks.}

\hypersetup{
  pdftitle={Nested minimum covers of field-reduced Grassmannians},
  pdfauthor={Mingli Yuan},
  pdfsubject={math.CO, math.RA. MSC2020 15A03, 12F10, 51E20},
  pdfkeywords={field reduction, Grassmannians, subspace covers,
               scalar extension, flags, independent representatives}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\ext}{\bigwedge}
\newcommand{\pos}[1]{\left[#1\right]_{+}}

\title{\vspace{-1.4em}Nested minimum covers of\\field-reduced Grassmannians}
\author{Mingli Yuan}
\date{December 23, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(F/K\) be finite separable of degree \(d\), let \(L/K\) be any
field extension, and fix \(1\le r<n\). Regard the \(r\)-planes in
\(F^n\) as \(rd\)-dimensional \(K\)-spaces and extend this fixed
family to \(L\). A \(t\)-cover is an \(L\)-subspace meeting every
member in dimension at least \(t\). We compute the least intersection
dimension for any subspace and classify all covers of minimum dimension.
These minima can be attained in a single flag for \(1\le t\le rd\)
exactly when the field factors of \(F\otimes_K L\) have equal degrees
over \(L\). For \(L=F\) this characterizes Galois extensions.
We determine the first level where nesting fails and the extra
dimension required to retain a previously optimal flag.
One graph chart suffices even over finite fields.
\end{abstract}
\CoverClassification

\section{The nesting question}

Suppose a subspace must meet every member of a family in at least two
dimensions. If the requirement rises to three, can one keep the original
subspace and still attain the smallest possible dimension? For the family obtained by restricting scalars
on all planes in a fixed vector space, the answer can depend on
the field available to the observer.

Here is a concrete instance. Take an indeterminate \(u\) and put
\[
  K=\QQ(u^4-u),\qquad F=L=\QQ(u).
\]
View every two-dimensional \(F\)-subspace of \(F^3\) as an eight-dimensional
\(K\)-space, then extend scalars from \(K\) to \(L\). The resulting
spaces lie in an \(L\)-space of dimension twelve. The unique minimum
\(2\)-cover has dimension three. Every minimum \(3\)-cover has
dimension six and meets that three-space only in zero. Keeping the
three-space raises the minimum to seven. Section~\ref{sec:example}
computes all eight levels.

\medskip
\noindent\textbf{The family.}
Throughout, \(F/K\) is finite separable of degree \(d\), \(L/K\) is any
field extension, and \(1\le r<n\). Write \(V=F^n\), considered as a
\(K\)-space, and \(V_L=V\otimes_K L\). Write
\(\Gr_F(r,F^n)\) for the set of \(r\)-dimensional \(F\)-subspaces.
For each such \(U\) put \(U_L=U\otimes_K L\). Our family is
\[
  \mathcal U_L=\{U_L:U\in\Gr_F(r,F^n)\}.
\]
We extend only the original members. For an arbitrary \(L\)-subspace \(H\le V_L\)
and \(1\le t\le rd\), define
\[
 \mu_L(H)=\min_{U_L\in\mathcal U_L}\dim_L(H\cap U_L),\qquad
 \tau_t(L)=\min\{\dim_L H:\mu_L(H)\ge t\}.
\]
A subspace with \(\mu_L(H)\ge t\) is a \emph{\(t\)-cover}.
We call it \emph{minimum} when its dimension is \(\tau_t(L)\).
A \emph{flag of minimum covers} through level \(k\) is a chain
\(H_1\subseteq\cdots\subseteq H_k\) with \(H_t\) minimum at level \(t\).
Without qualification we mean \(k=rd\).

\begin{theorem}[Nesting criterion]\label{thm:flag}
Write \(F\otimes_K L=\prod_{j=1}^{b} E_j\) as a product of fields.
There is a flag of minimum covers over \(L\) if and only if the degrees
\([E_j:L]\) are all equal. In particular the following are equivalent.
\begin{enumerate}
\item \(F/K\) is Galois.
\item There is a flag of minimum covers for every \(L/K\).
\item There is a flag of minimum covers for \(L=F\).
\end{enumerate}
The assertions also hold for the smaller family obtained from the
row spaces of \([I_r\ X]\), \(X\in F^{r\times(n-r)}\).
\end{theorem}

\noindent\textbf{A linear information model.}
An unknown input is a functional \(z\in V_L^*\). Store its values on
a basis of \(H\) before a request for \(z|_{U_L}\) is revealed. If a read
returns \(z(v)\) for any chosen \(v\in V_L\), and linear combinations
are free, exactly \(rd-\dim_L(H\cap U_L)\) additional reads suffice and
are necessary. The image of \(U_L\) modulo \(H\) has this dimension.
Lifts of a basis suffice. With fewer reads some requested vector
lies outside the span of all known vectors, so two inputs can agree
on the known values and differ there. A flag permits all earlier
forms to be retained. We count dimensions, with no charge for changing
a basis or discarding a form.

\medskip
\noindent\textbf{Background.}
Cao et al.\ use the \(t\)-covering number for \(t\)-intersecting
families \cite[Sec.~3]{CLWZ}. Our families need not be \(t\)-intersecting.
Over finite fields this construction is field reduction \cite[Sec.~2]{LV}.
For \(r=1\) the resulting projective subspaces form a Desarguesian
spread. Giuzzi and Pepe describe the conjugate tensor representation
of its Pl\"ucker image and linear sections testing incidence
\cite[Sec.~4, Prop.~4 and Thm.~13]{GP}.
The intersection threshold in Lemma~\ref{lem:ind} is a standard
Schubert condition. For its Pl\"ucker equations in finite Grassmannians
see \cite[Sec.~3.1]{RST}. We establish a spanning statement on one graph chart for arbitrary
\(r\). After separating the conjugates we apply Rado's theorem
\cite{Rado} and descend a largest maximizing set. The resulting
formula lets us decide when nested optima exist. This last question
is related to the chain condition of Wei and Yang \cite{WY}, where
one minimizes the support size of subcodes of each dimension.
\section{The intersection formula}\label{sec:formula}

Separability gives \(F\otimes_K L\simeq\prod_{j=1}^b E_j\), for example
by factoring a separable minimal polynomial over \(L\).
Set \(d_j=[E_j:L]\) and \([b]=\{1,\ldots,b\}\). We use the decomposition
\[
 V_L=\bigoplus_{j=1}^b E_j^n,\qquad
 V_J=\bigoplus_{j\in J}E_j^n,\qquad
 w(J)=\sum_{j\in J}d_j \quad(J\subseteq[b]).
\]
In particular \(V_\varnothing=0\) and \(w([b])=d\).
These subspaces are defined by the idempotents of the product algebra.
No invariance under those idempotents is assumed for \(H\).

\begin{theorem}[Least intersection]\label{thm:main}
For every \(L\)-subspace \(H\le V_L\),
\begin{equation}\label{eq:main}
 \mu_L(H)=\max_{J\subseteq[b]}
 \bigl(\dim_L(H\cap V_J)-(n-r)w(J)\bigr).
\end{equation}
Some graph \([I_r\ X]\) with \(X\in F^{r\times(n-r)}\) attains this minimum.
\end{theorem}

Each \(U_L\) meets \(V_J\) in dimension \(rw(J)\), since an \(F\)-basis
of \(U\) extends to an \(F\)-basis of \(F^n\). The dimension formula
inside \(V_J\) proves the lower bound in \eqref{eq:main}.
For each fixed \(H\), one \(X\) attains the largest of these bounds.
The optimizing \(X\) may depend on \(H\).

\begin{corollary}[All minimum covers]\label{cor:all}
For \(1\le t\le rd\) let \(s_t\) be the least subset sum of the
degrees \(d_j\) satisfying \(rs_t\ge t\). Then
\begin{equation}\label{eq:min}
 \tau_t(L)=t+(n-r)s_t.
\end{equation}
The set of minimum \(t\)-covers is the disjoint union
\begin{equation}\label{eq:all}
 \coprod_{\substack{J\subseteq[b]\\ w(J)=s_t}}
       \Gr_L\bigl(t+(n-r)s_t,V_J\bigr).
\end{equation}
\end{corollary}
\begin{proof}
A \(t\)-cover has a witness \(J\) in \eqref{eq:main} with
\(\dim_L(H\cap V_J)\ge t+(n-r)w(J)\). As \(\dim_L V_J=nw(J)\),
we have \(rw(J)\ge t\). Equality in the resulting dimension bound
forces \(w(J)=s_t\) and \(H\subseteq V_J\). Conversely every space
in \eqref{eq:all} is a cover by the same formula. For two distinct
indices \(J,J'\) of weight \(s_t\) we have \(rw(J\cap J')<t\).
Every \(U_L\) meets \(V_{J\cap J'}\) in dimension \(rw(J\cap J')\),
so \(V_J\cap V_{J'}\) cannot contain a \(t\)-cover.
\end{proof}

For \(L=K\) the minimum is \(t+(n-r)d\).
Over a splitting field it is \(t+(n-r)\lceil t/r\rceil\).
For \(r=n\), excluded here, the sole request would be \(V_L\),
and every complete flag would be optimal regardless of \(F/K\).

\section{Separating the conjugates}\label{sec:split}

Choose a primitive element of \(F/K\) and let \(\Omega\) be the
splitting field over \(L\) of its minimal polynomial over \(K\).
Then \(\Omega/L\) is finite Galois. With
\(I=\operatorname{Hom}_K(F,\Omega)\), evaluation at the \(d\) roots
identifies \(F\otimes_K\Omega\) with \(\Omega^I\). Thus
\[
 \ol V=V_L\otimes_L\Omega=\bigoplus_{\sigma\in I}W_\sigma,\qquad
 W_\sigma=\Omega^n,\qquad
 \ol H=H\otimes_L\Omega.
\]
In these coordinates the graph with matrix \(X\) becomes the direct
sum of the graphs with matrices \(\sigma X\). Their entries are linked.
We first show why the least intersection can be computed as if the
graphs varied independently.

\begin{lemma}[Span of a chart]\label{lem:span}
In \(\ext^{rd}\ol V\), the Pl\"ucker lines of the extended graphs with
\(X\in F^{r\times(n-r)}\) span the whole summand
\[
 B=\bigotimes_{\sigma\in I}\ext^r W_\sigma.
\]
Its dimension is \(\binom{n}{r}^{d}\).
\end{lemma}
\begin{proof}
Fix an ordering of \(I\). Wedging the factors in that order identifies
\(B\) with a direct summand of the exterior power. Let \(p(Y)\)
be the wedge of the rows of \([I_r\ Y]\). The coordinates of \(p(Y)\)
are, up to signs, the square minors of \(Y\), including the empty
minor \(1\). Each size and pair of row and column sets occurs once.
A monomial in a minor determines those sets, so the distinct coordinates
have disjoint monomial supports. Each variable has degree at most one.

The extended graph has Pl\"ucker vector
\(\bigotimes_{\sigma}p(\sigma X)\), up to a nonzero scalar. To show that these vectors span
\(B\), we show that their coordinate functions on the set of matrices
\(X\) are linearly independent over \(\Omega\).

If \(K\) is infinite, expand each entry of \(X\) in a \(K\)-basis of
\(F\). On passing to \(\Omega\), the change from its \(d\) coefficients
to its \(d\) conjugates is invertible by separability. In independent
matrix variables \(Y_\sigma\) the products of the chosen minors have
disjoint monomial supports. The invertible change of variables preserves
linear independence, and evaluation on all \(K\)-valued coefficient
tuples is injective on polynomials because \(K\) is infinite.

If \(K=\FF_q\), identify \(F\) with \(\FF_{q^d}\subset\Omega\).
The conjugates are the entrywise powers \(X^{(q^i)}\), \(0\le i<d\).
In a product of monomials from the \(d\) minors, the exponent of
a given entry of \(X\) has the form
\[
  \sum_{i=0}^{d-1}\epsilon_i q^i,\qquad \epsilon_i\in\{0,1\}.
\]
Base-\(q\) expansion recovers the contribution from each factor,
including when \(q=2\). Hence distinct products of coordinates still
have disjoint supports, without cancellation inside any product.
The degree in each entry is at most \((q^d-1)/(q-1)<q^d\).
We evaluate on all of \(\FF_{q^d}\), including zero. Thus even
degree \(2^d-1\) when \(q=2\) causes no collision.
Successive univariate interpolation gives injectivity. This proves the claim
in both cases.
\end{proof}

\begin{lemma}[Independent choices]\label{lem:ind}
The minimum intersection dimension over the graph chart, and also over
\(\mathcal U_L\), equals
\[
 \min_{\substack{T_\sigma\le W_\sigma\\ \dim T_\sigma=r}}
 \dim_\Omega\left(\ol H\cap\bigoplus_{\sigma\in I} T_\sigma\right).
\]
\end{lemma}
\begin{proof}
For an \(rd\)-space \(T\le\ol V\), the condition
\(\dim(T\cap\ol H)\ge t\) is equivalent to
\begin{equation}\label{eq:inc}
 \ext^{rd}T\ \subseteq\
  (\ext^t\ol H)\wedge(\ext^{rd-t}\ol V).
\end{equation}
Extend a basis of \(T\cap\ol H\) separately to bases of \(T\) and
\(\ol H\), then complete their union to a basis of \(\ol V\).
The resulting basis wedge for \(T\) has exactly \(\dim(T\cap\ol H)\)
factors in \(\ol H\). The right side is spanned by basis wedges
with at least \(t\) such factors.

The right side of \eqref{eq:inc} is a linear subspace. If the condition
holds on the chart, Lemma~\ref{lem:span} puts all of \(B\) in that
subspace. This includes the Pl\"ucker lines of every independent
choice of the \(T_\sigma\). Conversely, every extended \(U_L\) is
such a direct sum, as one sees by taking conjugates of a basis.
Intersection dimensions are unchanged by extension from \(L\) to
\(\Omega\). The three families therefore have the same universal
thresholds \(t\).
\end{proof}

\begin{corollary}[A uniform finite test]\label{cor:test}
One can choose \(\binom{n}{r}^{d}\) graphs over \(F\), independently of
\(L,H,t\), that give the same least intersection dimension as the full
family for all \(L,H,t\).
\end{corollary}
\begin{proof}
Choose a basis of the span of the graph Pl\"ucker vectors in
\(\ext^{rd}_K V\), using vectors of the graphs themselves. By invariance
of rank under extension and Lemma~\ref{lem:span}, its size is
\(\binom{n}{r}^{d}\). The same basis spans all the original vectors
after any scalar extension, so \eqref{eq:inc} applies.
\end{proof}

\section{Independent representatives and descent}

For clarity we derive the deficiency form of the linear representative
theorem from its zero-deficiency case.

\begin{lemma}[Deficiency form of Rado's theorem {\cite{Rado}}]\label{lem:rado}
For subspaces \(D_1,\ldots,D_m\) of a finite-dimensional vector
space, the maximum size of an independent set obtained by choosing
one vector from each of some of the indexed spaces is
\[
 m-\delta,\qquad
 \delta=\max_{A\subseteq\{1,\ldots,m\}}
 \left(|A|-\dim\sum_{i\in A} D_i\right).
\]
\end{lemma}
\begin{proof}
Each \(A\) gives an upper bound, by counting representatives from
inside and outside \(A\). For sufficiency when \(\delta=0\), induct on
\(m\), the cases \(m\le1\) being immediate. If a nonempty proper
\(A\) attains equality, first choose representatives in \(A\). They
span \(D_A=\sum_{i\in A}D_i\). The remaining spaces in the quotient
by \(D_A\) satisfy the required inequalities by applying the original
ones to \(A\cup C\) for each set \(C\) of remaining indices. Apply
induction and lift. If there is no such \(A\), choose a nonzero
vector in \(D_m\) and quotient by its line. Every nonempty subset of
the other indices had at least one dimension to spare, so induction
again applies.

In general, replace each \(D_i\) by \(D_i\oplus Z\) in a common
enlargement, with \(\dim Z=\delta\). The zero-deficiency case gives
\(m\) independent representatives. Projecting away \(Z\) leaves rank
at least \(m-\delta\). Extract an independent subset.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(P:\ol V\to\ol V/\ol H\) be the quotient and write
\(W_A=\bigoplus_{\sigma\in A}W_\sigma\) for \(A\subseteq I\).
Apply Lemma~\ref{lem:rado} to \(r\) copies of each \(P(W_\sigma)\).
A maximizing subset in the deficiency formula may be taken to include
all copies of each space it uses, since adding the remaining copies
does not increase the dimension of the sum. Thus the deficiency is
\[
 \max_{A\subseteq I} f(A),\qquad
 f(A)=r|A|-\dim P(W_A)
     =\dim(\ol H\cap W_A)-(n-r)|A|.
\]
The maximum rank of \(P\) on \(\bigoplus T_\sigma\) in
Lemma~\ref{lem:ind} is exactly the maximum number of independent
representatives. In one direction take an independent subset of the
images of bases of the \(T_\sigma\). In the other direction lift the
chosen representatives in their respective \(W_\sigma\). Within each
block the lifts are independent and can be extended to \(r\) independent
vectors. Rank-nullity and Lemma~\ref{lem:ind} now give
\(\mu_L(H)=\max_A f(A)\).

Finally \(A\mapsto\dim P(W_A)\) is submodular, since the sum for a
union is the sum of the two images and the image for an intersection
is contained in their intersection. Hence
\[
 f(A)+f(C)\le f(A\cup C)+f(A\cap C).
\]
If both sets maximize \(f\), each term on the right must equal the
maximum. Thus the union of all maximizers is the unique largest one.
The semilinear action of \(\Gal(\Omega/L)\) preserves \(\ol H\) and
permutes the \(W_\sigma\). It preserves \(f\), hence fixes this largest
set as a set. Its orbits on \(I\) are the embeddings of the respective
\(E_j\) over \(L\), each orbit having size \(d_j\). This follows also
by grouping the roots of the separable minimal polynomial according
to its irreducible factors over \(L\). For a union of orbits indexed
by \(J\), \(W_A=V_J\otimes_L\Omega\) and \(|A|=w(J)\). Thus a union of
whole orbits attains the maximum, which proves \eqref{eq:main}.
\end{proof}

\section{Flags and the cost of retaining a cover}\label{sec:flags}

Write \(\tau_t(L\mid H_0)\) for the minimum dimension of
a \(t\)-cover containing \(H_0\). Put \([x]_+=\max(x,0)\).

\begin{proposition}\label{prop:retain}
For any \(H_0\le V_L\),
\begin{equation}\label{eq:ret}
 \tau_t(L\mid H_0)=\dim_L H_0+
 \min_{\substack{J\subseteq[b]\\rw(J)\ge t}}
 \pos{t+(n-r)w(J)-\dim_L(H_0\cap V_J)}.
\end{equation}
\end{proposition}
\begin{proof}
For a fixed witness \(J\) in \eqref{eq:main}, adjoining one dimension
to \(H_0\) can increase its intersection with \(V_J\) by at most one.
The required increase is attainable by extending a basis of
\(H_0\cap V_J\) inside \(V_J\), since \(t+(n-r)w(J)\le nw(J)\).
Minimize over \(J\).
\end{proof}

\clearpage
\begin{theorem}[First failure of nesting]\label{thm:jump}
Suppose the smallest degree \(a\) occurs \(c\) times and there is a
larger degree. Let \(\rho\) be the smallest degree not divisible by
\(a\), with \(\rho=\infty\) if there is none. Put \(p=c\) if \(\rho=\infty\), and otherwise
put \(p=\min\{c,\lfloor\rho/a\rfloor\}\). Define
\[
 k=rpa,\qquad t=k+1 .
\]
A flag of minimum covers exists through level \(k\). Every such flag
ends at \(V_A\) for some \(p\) indices of degree \(a\).
For every such endpoint, if \(h=\min_{j\notin A} d_j\), then
\begin{align}
 \tau_t(L\mid V_A)&=t+(n-r)(pa+h),\label{eq:exact}\\
 \tau_t(L\mid V_A)-\tau_t(L)&=(n-r)(pa+h-s_t)>0.\label{eq:jump}
\end{align}
Thus \(t\) is the first level at which simultaneous optimality fails.
\end{theorem}
\begin{proof}
The positive subset sums up to \(pa\) are exactly \(a,2a,\ldots,pa\).
Indeed all degrees in this range are multiples of \(a\), and there
are enough copies of \(a\). Order any \(p\) such copies and adjoin
their blocks one at a time. At level \(rja\) take the full sum of the
first \(j\) blocks. At levels \(r(j-1)a+i\), \(1\le i\le ra\), adjoin
to the preceding full sum the first \((n-r)a+i\) basis vectors of
block \(j\). Corollary~\ref{cor:all} gives optimality throughout.

Conversely, at each level \(rja\) a minimum cover has dimension \(nja\).
By \eqref{eq:all} it must equal \(V_{A_j}\) for an index set of weight
\(ja\). In a flag the index sets are nested, so each difference
\(A_j\setminus A_{j-1}\), starting with \(A_0=\varnothing\), has
weight \(a\). It consists of one index of degree \(a\). This proves
the assertion about the endpoint.

For a witness \(J\) at level \(t\) put
\(x=w(A\setminus J)\), \(y=w(J\setminus A)\). Then \(w(J)>pa\)
forces \(y\ge h\). Any cover \(H\) containing \(V_A\) with witness
\(J\) satisfies
\[
 \dim_L H\ \ge\ nx+t+(n-r)w(J)
     =t+(n-r)(pa+y)+rx.
\]
Here \(V_{A\setminus J}\cap V_J=0\).
Adjoin \(1+(n-r)h\le nh\) dimensions in one new block of degree \(h\)
to \(V_A\). This attains the bound with \(x=0,y=h\) and proves
\eqref{eq:exact}.

If \(p<c\), then \(h=a\) and \(pa<\rho<(p+1)a\), so \(s_t\le\rho<pa+h\).
If \(p=c\), then \(h>a\), and replacing one index of \(A\) by one
of degree \(h\) gives a weight \(pa-a+h\) strictly between \(pa\)
and \(pa+h\). In both cases \eqref{eq:jump} follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flag}]
For equal degrees the preceding construction runs through all
\(b\) blocks. Here is also a direct obstruction for unequal degrees.
At each positive subset sum \(s\), an optimum at level \(rs\) must
be a full \(V_J\) of weight \(s\), by \eqref{eq:all}. In a flag these
nonempty index sets form a strict chain of length at most \(b\).
But if a degree exceeds the smallest, put it first in an ordering.
The \(b\) positive prefix sums then miss the smallest degree, giving
at least \(b+1\) distinct positive sums.

If \(F/K\) is Galois, all embeddings in \(I\) have the same image.
Thus precomposition by \(\Gal(F/K)\) is transitive on \(I\) and commutes
with \(\Gal(\Omega/L)\). It permutes the orbits of the latter group
transitively. Hence all \(d_j\) are equal for each \(L\). Conversely, \(F\otimes_K F\) has a factor of
degree one via multiplication. Equality of the degrees forces the
minimal polynomial of a primitive element to split over \(F\).
Since \(F/K\) is separable, it is Galois. The chart assertion follows
from Theorem~\ref{thm:main}.
\end{proof}

\medskip
\noindent\textbf{A count over \(F\).}
For \(L=F\), linear factors correspond to \(K\)-embeddings \(F\to F\).
Their number is \(c=|\operatorname{Aut}_K(F)|\), which by \eqref{eq:all}
is also the number of minimum \(r\)-covers, one full block per linear
factor. If \(c<d\), then \(a=1\) and \(p=c\) in Theorem~\ref{thm:jump}.
If \(c=d\), the flag reaches \(rd\). In either case the longest optimal
initial flag has length \(r|\operatorname{Aut}_K(F)|\).

\clearpage
\section{Examples}\label{sec:example}

\subsection{Consecutive optima with zero intersection}
Take \(K=\QQ(u^4-u)\), \(F=L=\QQ(u)\) as in the introduction.
The elements \(1,u,u^2,u^3\) are linearly independent over \(K\).
After clearing denominators, the nonzero terms \(P_i(u^4-u)u^i\)
in a putative dependence have different leading degrees modulo four.
Over \(L\) the minimal polynomial factors as
\[
 X^4-X-(u^4-u)=(X-u)(X^3+uX^2+u^2X+u^3-1).
\]
The cubic is irreducible. A factorization over \(\QQ(u)\) would give
a monic factorization over \(\QQ[u]\) by Gauss's lemma. Specializing
\(u=2\) would factor \(X^3+2X^2+4X+7\), which has no rational root.

Write \(V_L=V_{\{1\}}\oplus V_{\{2\}}\) in the order of degrees
\(1,3\). For \(n=3,r=2\) the complete calculation is
\[
\begin{array}{c|rrrrrrrr}
 t & 1&2&3&4&5&6&7&8\\
 \hline
 s_t & 1&1&3&3&3&3&4&4\\
 \tau_t(L)&2&3&6&7&8&9&11&12\\
 \tau_t(L\mid V_{\{1\}})&3&3&7&8&9&10&11&12
\end{array}
\]
The unique minimum \(2\)-cover is \(V_{\{1\}}\). All minimum
\(3\)-covers are six-spaces in \(V_{\{2\}}\). The cost of retaining
the old cover is one extra dimension at level three. More generally,
for \(r=2\) and any \(n\ge3\), the same transition costs \(n-2\)
extra dimensions by \eqref{eq:jump}. Figure~\ref{fig:retention} shows
one choice of the three covers when \(n=3\).

\begin{figure}[!ht]
\centering
% Figure 1. Each filled unit has dimension one. All counts are over L.
% This input uses only TikZ and the ordinary LaTeX math fonts.
\begingroup%
\definecolor{FirstBlock}{HTML}{15586C}%
\definecolor{SecondBlock}{HTML}{A64923}%
\definecolor{CoverInk}{HTML}{203340}%
\definecolor{CellEdge}{HTML}{91A1AB}%
\definecolor{CellFill}{HTML}{F3F6F7}%
\begin{tikzpicture}[x=1mm,y=1mm,
  every node/.style={text=CoverInk,inner sep=0pt,font=\small},
  top/.style={font=\small\bfseries},
  rowname/.style={anchor=west},
  blank/.style={fill=CellFill,draw=CellEdge,line width=.35pt},
  takenA/.style={fill=FirstBlock,draw=FirstBlock,line width=.35pt},
  takenB/.style={fill=SecondBlock,draw=SecondBlock,line width=.35pt}]
  \node[top,anchor=west] at (0,34) {Cover};
  \node[top,text=FirstBlock] at (52.6,34) {$V_{\{1\}}$};
  \node[top,text=SecondBlock] at (97.6,34) {$V_{\{2\}}$};
  \node[top] at (141,34) {Dimension};
  \draw[CellEdge,line width=.45pt] (0,30) -- (151,30);
  \node[rowname] at (0,24.5) {Minimum $2$-cover};
  \node[rowname] at (0,14.7) {Minimum $3$-cover};
  \node[rowname] at (0,4.9) {$3$-cover retaining $V_{\{1\}}$};
  \foreach \y/\na/\nb/\total in {24.5/3/0/3,14.7/0/6/6,4.9/3/4/7}{
    \foreach \k in {1,...,3}{
      \ifnum\k>\na\relax \def\cellstyle{blank}\else\def\cellstyle{takenA}\fi
      \path[\cellstyle] ({52.6+6.4*(\k-2)-2.72},{\y-2.72}) rectangle ++(5.44,5.44);
    }
    \foreach \k in {1,...,9}{
      \ifnum\k>\nb\relax \def\cellstyle{blank}\else\def\cellstyle{takenB}\fi
      \path[\cellstyle] ({97.6+6.4*(\k-5)-2.72},{\y-2.72}) rectangle ++(5.44,5.44);
    }
    \node[font=\normalsize\bfseries] at (141,\y) {\total};
  }
  \draw[CellEdge,line width=.45pt] (0,0) -- (151,0);
\end{tikzpicture}%
\endgroup%
\caption{The transition from level two to level three for degrees
\(1,3\). Each cell represents one dimension. The two minimum
covers have zero intersection. Keeping the first block requires at least four
more dimensions in the second block, for a total of seven.}
\label{fig:retention}
\end{figure}

\subsection{A pair of levels versus an entire flag}
Take \(K=\QQ\) and \(F=L=\QQ(\sqrt[4]{2})\) in the real numbers.
The Eisenstein polynomial \(X^4-2\) has two linear factors and one
irreducible quadratic over \(F\), giving degrees \(1,1,2\).
For \(r=1\), a minimum cover at level two can be either the full
quadratic block or the sum of the two linear blocks. The former
extends optimally to level three by adjoining either full
block of degree one, but cannot contain a minimum cover at level one.
The latter can be reached optimally from level one, but cannot
extend optimally to level three. Every optimum at level three extends to the whole space at level
four. Thus each consecutive pair admits compatible choices, yet
there is no optimal flag through level three. The penalty in
Theorem~\ref{thm:jump} presupposes optimality at every earlier level.

\clearpage
\noindent Write \(A,B,C\) for the three blocks, of dimensions \(n,n,2n\),
respectively. Figure~\ref{fig:flags} displays all the possible
inclusions between successive levels.

\begin{figure}[!ht]
\centering
% Figure 2. Edges record all inclusions between successive levels.
% The two colors distinguish the two components. Connectivity is also
% visible in monochrome from the arrows and the node labels.
\begingroup%
\definecolor{RouteOne}{HTML}{15586C}%
\definecolor{RouteTwo}{HTML}{A64923}%
\definecolor{FlagInk}{HTML}{203340}%
\definecolor{FlagRule}{HTML}{91A1AB}%
\begin{tikzpicture}[x=1mm,y=1mm,
  head/.style={font=\small,text=FlagInk,inner sep=0pt},
  vertex/.style={font=\normalsize,minimum width=24mm,minimum height=8mm,
    inner sep=.4mm,rounded corners=1.2mm,line width=.65pt},
  leftgroup/.style={vertex,draw=RouteOne,text=RouteOne,fill=RouteOne!5},
  rightgroup/.style={vertex,draw=RouteTwo,text=RouteTwo,fill=RouteTwo!5},
  edge/.style={-{Stealth[length=2.3mm,width=1.7mm]},
    line width=.8pt,shorten >=.65mm,shorten <=.65mm}]
  \foreach \x/\t in {14/1,55/2,96/3,137/4}{
    \node[head] at (\x,43.5) {Level $t=\t$};
    \draw[FlagRule,line width=.4pt] ({\x-13},39.5) -- ({\x+13},39.5);
  }
  \node[leftgroup] (A) at (14,32) {$A$};
  \node[leftgroup] (B) at (14,7) {$B$};
  \node[leftgroup] (AB) at (55,27.5) {$A\oplus B$};
  \node[rightgroup] (C) at (55,11.5) {$C$};
  \node[rightgroup] (AC) at (96,32) {$A\oplus C$};
  \node[rightgroup] (BC) at (96,7) {$B\oplus C$};
  \node[rightgroup] (V) at (137,19.5) {$V_L$};
  \draw[edge,RouteOne] (A.east) -- ([yshift=1.4mm]AB.west);
  \draw[edge,RouteOne] (B.east) -- ([yshift=-1.4mm]AB.west);
  \draw[edge,RouteTwo] ([yshift=1.4mm]C.east) -- (AC.west);
  \draw[edge,RouteTwo] ([yshift=-1.4mm]C.east) -- (BC.west);
  \draw[edge,RouteTwo] (AC.east) -- ([yshift=1.4mm]V.west);
  \draw[edge,RouteTwo] (BC.east) -- ([yshift=-1.4mm]V.west);
\end{tikzpicture}%
\endgroup%
\caption{Every vertex is a minimum cover, and each arrow is an
inclusion. The only second-level space reachable from level one
is \(A\oplus B\). The only one that can reach level three is \(C\).
No directed path passes through all four levels.}
\label{fig:flags}
\end{figure}

\subsection{A gap before all smallest blocks are used}
Degrees \(2,2,3\) give \(a=2\), \(c=2\), \(\rho=3\), and \(p=1\).
A flag fails at \(2r+1\), although a second block of degree two
is still available. The next optimum uses the degree-three block.
Keeping the first block requires weight four and costs \(n-r\)
additional dimensions.

In fact every list of positive degrees with sum \(d\) can occur.
Let \(M=\QQ(x_1,\ldots,x_d)\) in independent variables, let
\(K=M^{S_d}\) for the permutation action, and take \(F=K(x_1)\).
Partition the indices into parts of the given sizes and let \(G\)
be the product of the symmetric groups on the parts. Set \(L=M^G\).
The polynomial \(\prod_i(X-x_i)\) is irreducible over \(K\), since
any polynomial over \(K\) vanishing at \(x_1\) vanishes at all \(x_i\).
Over \(L\) the products for the individual parts are irreducible by
the same argument within each part. They have the required degrees.

\subsection{Finite fields}
Let \(K=\FF_q\), \(F=\FF_{q^d}\), \(L=\FF_{q^e}\). On the embeddings
of \(F\), the \(q^e\)-power map acts by adding \(e\) modulo \(d\).
Consequently there are \(g=\gcd(d,e)\) factors of degree \(a=d/g\).
With \(m=\lceil t/(ra)\rceil\), we obtain
\[
 \tau_t(L)=t+(n-r)am,\qquad
 \#\{\text{minimum }t\text{-covers}\}=
 \binom{g}{m}\genfrac{[}{]}{0pt}{}{nam}{t+(n-r)am}_{q^e}.
\]
The Gaussian coefficient counts subspaces of the specified dimension
in each summand of \eqref{eq:all}. For \(n=d=2,r=t=1,q=5\), there
are \(156\) minimum covers of dimension three over \(\FF_5\) and two
of dimension two over \(\FF_{25}\). Projectively the latter are the
classical conjugate transversal lines of a regular spread
\cite[p.~87]{BJW}. The counts persist for the \(25\) graphs alone.
By Corollary~\ref{cor:test}, four graphs preserve every threshold over
every working field.

\clearpage
\noindent\textbf{Sharpness over \(\FF_5\).}
Four graphs are necessary and sufficient. To see sufficiency explicitly, write
\(\FF_{25}=\FF_5(\theta)\), \(\theta^2=2\). For the graph of
multiplication by \(u+v\theta\), the two rows in coefficient coordinates
are \((1,0,u,v)\) and \((0,1,2v,u)\). Four of the Pl\"ucker coordinates,
up to signs, are \(1,u,v,u^2-2v^2\). The evaluation matrix of these
functions at \(0,1,-1,\theta\) in that order has determinant \(-2\).
These four graphs attain the rank in Lemma~\ref{lem:span}.

For necessity, work already over \(\FF_5\). Any three distinct members
\(P,Q,R\) are pairwise complementary, so \(R\) is the graph of an
isomorphism \(T:P\to Q\). For any line \(\ell\le P\), the plane
\(\ell\oplus T\ell\) meets all three nontrivially. Over \(\FF_5\)
the full family requires dimension three. Thus no three members
can suffice even at this one threshold over the base field.

\medskip
\noindent\textbf{Scope.}
Equal Pl\"ucker span suffices to preserve all intersection minima.
Corollary~\ref{cor:test} gives an upper bound. The minimum number of
tests preserving \(\mu_L(H)\) for every \(H,L\) in general remains a
separate question.

\CoverMetadata

\end{document}